\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,enumitem}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor,eso-pic,xurl}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Cyclic Algebras Generate the 7-Torsion of the Brauer Group of Every Field of Positive Characteristic},
  pdfauthor={Dave Goel}
}

\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\newcommand{\stmtname}{}
\theoremstyle{plain}
\newtheorem*{stmtplain}{\stmtname}
\newenvironment{stmt}[2][]{\renewcommand{\stmtname}{#2}\if\relax\detokenize{#1}\relax\begin{stmtplain}\else\begin{stmtplain}[{#1}]\fi}{\end{stmtplain}}

\title[Cyclic generation of the 7-torsion of the Brauer group]{Cyclic Algebras Generate the 7-Torsion of the Brauer Group of Every Field of Positive Characteristic}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25326072}{December 17, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/REMKB.WAAFH}{mathpreprints.org/REMKB.WAAFH}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove that over every field of positive characteristic the 7-torsion of the Brauer group is generated by cyclic algebras of degree seven. There are no restrictions on the transcendence degree, the cohomological dimension or the roots of unity of the field. This answers, in positive characteristic, the first prime case listed as open in the survey of Auel, Brussel, Garibaldi and Vishne.

More generally, let \(L\) be any cyclic extension of degree six obtained by extending the finite constants of a field \(F\) of odd characteristic. We prove that every element of the second Milnor \(K\)-group of \(L\) modulo any prime greater than three is a sum of symbols having an entry in \(F\). A trace-zero calculation in the cubic subfield couples multiplication by three on a quadratic parameter with an operator on the cubic trace-zero plane. Iterating gives invariance under dilation by nine. The action of a nonsplit torus and this dilation on the projective line over the constants forces the remaining symbols to vanish.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_albert-cyclic-generation-prime-seven/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-17, 22:04 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25326072}{doi:10.5281/zenodo.25326072} (latest \href{https://doi.org/10.5281/zenodo.25326071}{25326071}) $\cdot$ \href{https://github.com/david44hello/paper_albert-cyclic-generation-prime-seven/tree/v1}{GitHub v1} $\cdot$ \href{https://mathpreprints.org/REMKB.WAAFH/mv1/}{mv1}
\item \textbf{2026-12-24, 04:12 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25587221}{doi:10.5281/zenodo.25587221} $\cdot$ \href{https://github.com/david44hello/paper_albert-cyclic-generation-prime-seven/tree/v2}{GitHub v2} $\cdot$ \href{https://mathpreprints.org/REMKB.WAAFH/mv2/}{mv2}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_albert-cyclic-generation-prime-seven/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}

\begin{itemize}
\tightlist
\item
  We prove cyclic generation in degree seven over every field of positive characteristic.
\item
  The new descent statement concerns symbols over an extension of degree six. It works modulo every prime greater than three and requires no roots of unity in the ground field.
\end{itemize}

For a field \(F\), let \(\operatorname{Br}(F)[m]\) denote the subgroup of the Brauer group killed by \(m\). A cyclic algebra of degree \(m\) is given by a cyclic extension \(E/F\) of degree \(m\), a generator \(\gamma\) of its Galois group and a parameter \(a\in F^\times\). It is generated by \(E\) and an element \(z\) with \(z^m=a\) and \(zxz^{-1}=\gamma(x)\) for \(x\in E\) (matching the convention \(y^{-1}xy=\sigma(x)\) of \cite[{Proposition 2.5.2}]{GS} via \(\sigma=\gamma^{-1}\)).

Auel, Brussel, Garibaldi and Vishne \cite[{Problems 3.1--3.2}]{ABGV} and Becher and Bing\"ol \cite[{Question 1.1}]{BB} ask whether the \(m\)-torsion is generated by classes of cyclic algebras of degrees dividing \(m\). They trace the question to Albert's 1936 work \cite{Alb36}. Albert's conjecture on p.~126 concerns division algebra factors of prescribed degrees and exponents (whereas Theorem 18 on p.~125 treats cyclic factors in characteristic \(p\)); the modern question requires cyclic factors in general. The survey \cite{ABGV} singles out seven as the first open prime, following the positive answers for \(m=2\) \cite{Mer81}, \(m=3\) \cite{Mer83}, and \(m=5\) \cite{Mat08}. When \(m\) is a prime different from the characteristic, adjoining a primitive \(m\)-th root of unity permits an application of the Merkurjev--Suslin theorem. The difficulty is to descend the resulting symbols.

\begin{stmt}{Theorem A}
Let \(F\) be any field of positive characteristic. Then \(\operatorname{Br}(F)[7]\) is generated by the classes of cyclic algebras of degree seven.
\end{stmt}

This is a statement about sums in the Brauer group. It leaves open whether every division algebra of degree seven is itself cyclic. The characteristic-seven case is classical. For any other characteristic the degree of the cyclotomic extension divides six. In degrees one, two and three the cyclic generation descent is due to Merkurjev \cite{Mer83} (see \cite[{p. 10}]{ABGV}); in \S{}2 we give a self-contained argument putting the symbols in the needed form (cf.~the Bass--Tate lemma \cite[{Proposition 7.2.8 and Corollary 7.2.10}]{GS} in degree two). We address the remaining degree by proving the following result.

\begin{stmt}{Theorem B}
Let \(F\) have odd positive characteristic and let \(L\) be obtained from \(F\) by adjoining a finite field. Suppose \([L:F]=6\). For every prime \(\ell>3\) one has
\[
K_2^M(L)/\ell
=\left\langle\,\{a,z\}: a\in F^\times,\ z\in L^\times\,\right\rangle. \tag{1}
\]
\end{stmt}

Here \(K_2^M\) denotes Milnor \(K\)-theory in degree two. We use odd characteristic to present the quadratic subfield by a nonsquare in the finite constants and to divide by two in the cubic calculation. In characteristic two the seventh cyclotomic extension already has degree dividing three. The equality even allows \(\ell\) equal to the characteristic. In fact the proof of Theorem B uses only symbol identities and invertibility of two and three on the indicated quotient.

We first reduce the quotient by the right side of (1) to pairs of elements from the quadratic and cubic subfields. A rational function with zeros at two opposite quadratic elements and three poles counted with multiplicity then turns a relation on the cubic trace-zero plane into a simultaneous change of the two entries. Applying that change twice leaves a dilation on the quadratic entry. A finite group acting on the projective line makes this dilation decisive.

\section{Reduction to two subfields}

We write the symbol group additively, with multiplicative entries. It is generated by bilinear symbols with \(\{a,1-a\}=0\) for \(a\ne 0,1\). We use skew symmetry and \(\{a,a\}=\{a,-1\}\) \cite[{\S{}7.1, Proposition 7.1.1 and Lemma 7.1.2}]{GS}. In particular the symbols are alternating modulo an odd prime.

\begin{stmt}[{cf.~\cite[{Corollary 7.2.10}]{GS} in degree two; yielding the degree-at-most-three descent of \cite{Mer83}, \cite[{p. 10}]{ABGV}}]{Lemma 2.1}
If \(E/D\) has degree at most three, \(K_2^M(E)\) is generated by symbols with one entry in \(D^\times\).
\end{stmt}

\begin{proof}
For degree two or three choose \(z\in E\setminus D\) and put \(U=D+Dz\). For any \(x\in E^\times\), the planes \(U\) and \(xU\) meet in positive dimension. Thus \(x\) is a ratio of two nonzero elements of \(U\). Modulo the indicated subgroup it suffices to consider \(\{z-c,z-e\}\) with \(c,e\in D\). If \(c=e\) use the formula for a repeated entry. Otherwise apply the Steinberg relation to \((z-c)/(e-c)\), whose complement is \(-(z-e)/(e-c)\). This proves the lemma, the degree-one case being immediate.
\end{proof}

Choose a finite field \(k'\) with \(L=Fk'\) inside a common algebraic closure, and put \(k=F\cap k'\). Restriction identifies \(\operatorname{Gal}(L/F)\) with \(\operatorname{Gal}(k'/k)\): \(L/F\) is Galois and the restriction to \(k'\) has fixed field \(k\), so \([k':k]=6\). Choose a nonsquare \(d\in k^\times\); since \([k':k]\) is even, \(k'\) contains an element \(i\) with \(i^2=d\), and \(i\notin k\) implies \(i\notin F\). Write
\[
N=F(i),\qquad [M:F]=3,\qquad N,M\subset L. \tag{2}
\]
These are the unique intermediate fields of the respective degrees. Let \(\tau\) fix \(M\) and send \(i\) to \(-i\). Let \(\sigma\) generate \(\operatorname{Gal}(M/F)\).

Denote the quotient of \(K_2^M(L)/\ell\) by the right side of (1) by \(C\). All subsequent symbol calculations through \S{}5 take place in \(C\). If \(y\in L^\times\) satisfies \(y^m\in F^\times\) for some integer \(m\) prime to \(\ell\), then \(y\) may be dropped from any product in a slot in \(C\) (as \(m\{y,z\}=\{y^m,z\}=0\) and \(m\) is invertible modulo \(\ell\)). In particular this applies to \(i\).

\begin{stmt}{Lemma 2.2}
The group \(C\) is generated by
\[
H(t,u)=\{t-i,u\},\qquad t\in F,\quad u\in M^\times. \tag{3}
\]
For fixed \(u\) this function extends to the projective line by \(H(\infty,u)=0\) and satisfies \(H(0,u)=0\) and \(H(-t,u)=-H(t,u)\).
\end{stmt}

\begin{proof}
Apply Lemma 2.1 first to \(L/M\). For a generator \(\{m,z\}\), \(m\in M^\times\), we have
\[
(1+\tau)\{m,z\}=\{m,z\tau(z)\}=0,
\]
the last equality by the lemma for \(M/F\). Thus \(\tau\) acts by negation. Now apply the lemma to \(L/N\). For \(a\in N^\times\) we have \(a\tau(a)\in F^\times\), so
\[
-\{a,z\}=\{\tau(a),\tau(z)\}=-\{a,\tau(z)\},
\qquad 2\{a,z\}=\{a,z\tau(z)\}.
\]
The second entry on the right lies in \(M^\times\). Every \(a\) outside \(F\) is an \(F^\times\)-multiple of some \(t-i\). Division by two is possible in \(C\). Finally \(i^2=d\) and \((t-i)(t+i)=t^2-d\in F^\times\) give the asserted values and sign.
\end{proof}

We will use the multiplicative group
\[
V=M^\times/\bigl(F^\times M^{\times\ell}\bigr)
\]
as an \(\mathbb F_\ell\)-vector space, writing \([u]\) for the class of \(u\). For fixed \(t\), (3) factors through \(V\). Put \(U_0=\ker(\operatorname{Tr}_{M/F}:M\to F)\). Separability makes the trace a nonzero linear functional, so \(U_0\) has dimension two even in characteristic three. Intersecting \(U_0\) with \(xU_0\) as above shows that the classes of nonzero elements of \(U_0\) span \(V\). Those in \(F\) contribute zero. Also \(1+\sigma+\sigma^2\) acts as zero on \(V\) by the norm identity. Consequently
\[
(\sigma-1)(\sigma+2)=-3\quad\text{on }V. \tag{4}
\]
Thus the classes of \(\sigma u/u\) with \(u\in U_0\setminus F\) span \(V\) as well.

\section{A cubic calculation}

Choose \(u\in U_0\setminus F\), put \(v=\sigma u\), \(w=\sigma^2u\), and define
\[
b=\frac{u-v}{u+v},\qquad b'=\sigma b,\qquad b''=\sigma^2 b,
\qquad T=b+b'+b''. \tag{5}
\]
All three of \(u,v,w\) are nonzero and pairwise distinct, and their sum is zero. The denominators in (5) and its conjugates are \(-w,-u,-v\). The following identities are identities of triples with multiplicities. No primitivity assertion about \(b\) is needed.

\begin{stmt}{Lemma 3.1}
We have \(b\notin\{0,1,-1,3,-3\}\), \(T\in F^\times\) and
\[
bb'+b'b''+b''b=-9,\qquad bb'b''=-T,\qquad
b(b^2-9)=T(b^2-1). \tag{6}
\]
\end{stmt}

\begin{proof}
Nonvanishing follows from \(u\ne v\). Direct subtraction and addition give
\[
(u+v)(b-1)=-2v,\quad (u+v)(b+1)=2u,\quad
(u+v)(b-3)=-2(v-w),\quad (u+v)(b+3)=2(u-w).
\]
These expressions are nonzero in every odd characteristic, including three, where the last two excluded values coincide with zero, and five, where they are \(-2,2\).

Using \(b=(v-u)/w\) and its cyclic rotations, multiply the symmetric expressions by \(uvw\). With cyclic sums taken over \((u,v,w)\) we obtain
\[
\begin{aligned}
uvw\,T&=\sum_{\mathrm{cyc}}uv(v-u)=-(v-u)(w-v)(u-w),\\
uvw\,(bb'+b'b''+b''b)
&=\sum_{\mathrm{cyc}}v(v-u)(w-v)\\
&=-2(u^3+v^3+w^3)-3uvw=-9uvw.
\end{aligned}
\]
In the second calculation \(u+w=-v\) and the sum of the cubes is \(3uvw\). The first calculation gives both \(T\ne0\) and the product formula. Substituting \(b\) in \((Z-b)(Z-b')(Z-b'')=Z^3-TZ^2-9Z+T\) proves (6).
\end{proof}

In particular if \(F\) contains a primitive cube root of unity, an eigenvector of \(\sigma\) in \(U_0\) can give \(b\in F\). The argument includes this case. Indeed for \(\sigma u=\xi u\) with \(\xi\in F\) the class of \(\sigma u/u\) is already zero in \(V\). In characteristic three a fixed vector belongs to \(F\) and was excluded from (5).

\section{A relation between symbols}

Put \(\beta=ib\) and consider
\[
R(Z)=\frac{(Z-i)(Z+i)}{Z(Z-3i)(Z+3i)}. \tag{7}
\]
In characteristic three the denominator is \(Z^3\). By (6),
\[
R(\beta)=\frac{b^2-1}{ib(b^2-9)}=\frac{1}{iT}.
\]
This is a nonzero element whose square lies in \(F^\times\). Since \(\tau(\beta)=-\beta\) and \(\beta\ne 0\), we have \(\beta\notin F\). For \(t\in F^\times\) all factors of \(R(t)\) are nonzero. Neither \(i\) nor \(-i\) lies in \(F\), and the same holds for \(\pm3i\) unless they vanish. Also \(R(t)\in F^\times\). Hence in \(C\)
\[
0=\{t-\beta,R(t)/R(\beta)\}. \tag{8}
\]

\begin{stmt}{Lemma 4.1}
If the characteristic differs from three, then
\[
H\left(t,\frac{b-1}{b+1}\right)
=H\left(t/3,\frac{b-3}{b+3}\right). \tag{9}
\]
In characteristic three the left side is zero.
\end{stmt}

\begin{proof}
We spell out the cancellations. For each linear factor with root \(c\) in (7) set
\[
D_c=\left\{t-\beta,\frac{t-c}{\beta-c}\right\}.
\]
First take \(t\ne0\). The element \(q=(t-c)/(\beta-c)\) differs from zero and one. As \(t-\beta=(\beta-c)(q-1)\), the Steinberg relation and alternation (since \(\{q-1,q\}=\{-1,q\}=0\) and \(\{\beta-c,\beta-c\}=\{\beta-c,-1\}=0\) modulo odd \(\ell\)) give
\[
D_c=\{\beta-c,q\}+\{q-1,q\}
=\{\beta-c,t-c\}-\{\beta-c,\beta-c\}
=\{\beta-c,t-c\}. \tag{10}
\]
In particular \(D_0=\{\beta,t\}=0\) since \(t\in F^\times\). Equivalently the pole contributes \(\{t-\beta,\beta/t\}=-\{-\beta,t\}+\{-\beta,\beta\}=0\).

Expansion of (8), counting repeated factors separately, now gives
\[
0=D_i+D_{-i}-D_0-D_{3i}-D_{-3i}.
\]
For \(a=1\) or \(3\) with \(a\ne 0\) in \(F\), one can remove \(i\) from \(\beta-ia=i(b-a)\) and \(a\) from \(t-ia=a(t/a-i)\). Moreover \((t-ia)(t+ia)\in F^\times\). Therefore
\[
\begin{aligned}
D_{ia}+D_{-ia}
&=\{b-a,t-ia\}+\{b+a,t+ia\}\\
&=\{(b-a)/(b+a),t/a-i\}\\
&=-H\left(t/a,\frac{b-a}{b+a}\right).
\end{aligned}
\]
This proves (9) or, in characteristic three, the vanishing assertion since all three pole contributions vanish. At \(t=0\) the statements follow from Lemma 2.2 without evaluating \(R\).
\end{proof}

\subsection{Returning to the same second entry}

On the additive trace-zero plane define \(J=\sigma-\sigma^2\). For the multiplicative entries of (9) the computations in Lemma 3.1 give
\[
\frac{b-1}{b+1}=-\frac{\sigma u}{u},\qquad
\frac{b-3}{b+3}=\frac{v-w}{w-u}=\frac{Ju}{\sigma(Ju)}. \tag{11}
\]
In characteristic three Lemma 4.1, the first equality in (11) and the spanning assertion after (4) already give \(C=0\).

Suppose henceforth that the characteristic is at least five. On \(U_0\) we have \(J^2=\sigma^2+\sigma-2=-3\). In particular \(Ju\) is nonzero and outside \(F\), since \(F\cap U_0=0\). Set \(P(t,u)=H(t,\sigma u/u)\). Equations (9) and (11) give
\[
P(t,u)=-P(t/3,Ju)=P(t/9,J^2u)=P(t/9,u).
\]
In the first step the minus sign inside the first ratio in (11) disappears because \(-1\in F^\times\), while inverting the second ratio negates the symbol. In the last step the common scalar \(-3\) cancels in the quotient of conjugates. Applying (4) to the second slot now gives
\[
H(9t,m)=H(t,m)\quad(m\in M^\times,\ t\in\mathbb P^1(F)). \tag{12}
\]
The scalar \(9\) acts on the parameter of the first entry. No multiplication of symbol values by \(9\) is involved.

\section{From dilation to negation}

Fix \(m\in M^\times\) and abbreviate \(h(t)=H(t,m)\). If the characteristic is five, the dilation in (12) is already negation. By Lemma 2.2 this gives \(2h(t)=0\) and hence \(h=0\).

For the other characteristics under consideration put \(c=9\) in \(k\). For \(s\in k\) let
\[
T_s(t)=\frac{st+d}{t+s},\qquad D(t)=ct.
\]
These transformations belong to \(\operatorname{PGL}_2(k)\), with the \(T_s\) realizing the action of the nonsplit torus \(k(i)^\times/k^\times\subset\operatorname{PGL}_2(k)\) (isomorphic to the norm-one torus via \(x\mapsto x/\bar x\)) on \(\mathbb P^1_k\). Multiplication of \(t-i\) by \(s-i\) has the form \((t+s)(T_s(t)-i)\) whenever \(t+s\ne0\). Consequently
\[
h(T_s(t))=h(t)+h(s),\qquad h(D(t))=h(t). \tag{13}
\]
This includes \(t=-s\) by the sign in Lemma 2.2, and \(t=\infty\) since \(T_s(\infty)=s\). Thus each element of the group generated by these transformations changes \(h\) by a constant, as follows by taking compositions and inverses. Elements fixing \(\infty\) preserve \(h\).

\begin{stmt}{Lemma 5.1}
For any finite field \(k\) of characteristic at least seven and any nonsquare \(d\in k^\times\), the transformations in (13) generate \(\operatorname{PGL}_2(k)\).
\end{stmt}

\begin{proof}
We have \(c^2-1=80\ne0\) in all these fields. The matrix of \(D T_{-x/c}D^{-1}\) is proportional to the matrix with rows \((-x,c^2d)\) and \((1,-x)\). Multiplying on the right by the matrix of \(T_x\) gives an affine transformation
\[
A_x(t)=\frac{(x^2-c^2d)t-xd(c^2-1)}{x^2-d}. \tag{14}
\]
Neither the denominator nor the slope is zero since \(d\) is a nonsquare. Thus \(A_x A_{-x}^{-1}\) is translation by \(-2xd(c^2-1)/(x^2-d)\).

For \(q=|k|\) the function \(x\mapsto x/(x^2-d)\) has the single preimage zero above zero and at most two preimages above any nonzero value, by a quadratic equation. Its image therefore has at least \((q+1)/2\) elements. The same holds after multiplication by the nonzero constant \(-2d(c^2-1)\). A proper additive subgroup has at most \(q/2\) elements, so we have obtained every translation. In particular for the prime fields of sizes seven, eleven and thirteen the lower bounds are four, six and seven, respectively.

Conjugating the translations by \(T_0(t)=d/t\) gives the lower unitriangular transformations. Together the two families generate the image of \(\operatorname{SL}_2(k)\) by elementary elimination. In detail, a zero pivot can first be made nonzero by a row addition. After clearing the two off-diagonal entries it suffices to express \(\operatorname{diag}(a,a^{-1})\). With \(U(a)\) and \(V(a)\) now denoting the upper and lower elementary matrices of parameter \(a\), the product \(U(a)V(-a^{-1})U(a)\) has rows \((0,a)\) and \((-a^{-1},0)\). Multiplying by the inverse of its value at one gives the desired diagonal.

The determinant modulo squares on \(\operatorname{PGL}_2(k)\) has kernel this image of \(\operatorname{SL}_2(k)\) and has order two as a quotient. Some \(T_s\) has nonsquare determinant. Indeed the norm from \(k(i)\) is onto \(k^\times\), since on the cyclic multiplicative group it is the \((q+1)\)-st power. A nonsquare norm \(a^2-db^2\) has \(b\ne0\), and dividing by \(b^2\) gives the determinant of \(T_{a/b}\). This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem B]
The remaining transformation \(t\mapsto -t\) now belongs to the group and fixes \(\infty\). By (13) it preserves \(h\). Lemma 2.2 shows that it negates \(h\). Thus \(h=0\) for each \(m\), and \(C=0\). This completes the proof in all odd positive characteristics.
\end{proof}

\section{Descent to the Brauer group}

\begin{proof}[Proof of Theorem A]
In characteristic seven use the classical characteristic-\(p\) generation theorem in \cite[{\S{}9.1, p. 260 and Theorem 9.1.4, p. 263}]{GS} with \(p=7\) and \(r=1\). It gives generation by the products of characters of order dividing seven and nonzero field elements. Each nontrivial character has order seven.

Suppose that the characteristic is different from seven. Write \(L=F(\zeta)\) for a primitive seventh root of unity \(\zeta\), and \(n=[L:F]\). Its Galois group embeds in \((\mathbb Z/7)^\times\), so \(n\) is one of \(1,2,3,6\). More precisely, let \(p=\operatorname{char}F\) and put \(k'=\mathbb F_p(\zeta)\), a finite field with \(L=Fk'\). As in \S{}2 the intersection \(k=F\cap k'\) gives \([k':k]=n\). In characteristic two, \(2^3-1=7\) gives \(k'=\mathbb F_8\), so \(n\) divides three.

By Lemma 2.1 (cf.~\cite{Mer83}, \cite[{p. 10}]{ABGV}) for \(n\le3\) and Theorem B for \(n=6\), every element of \(K_2^M(L)/7\) is a sum of symbols \(\{z,a\}\) with \(a\in F^\times\) and \(z\in L^\times\). Here we have used skew symmetry to put the ground field entry last.

Write \(H^j(E,-)\) for continuous Galois cohomology over \(E\), and \((a)_E\) for the Kummer class of \(a\) in \(H^1(E,\mu_7)\) \cite[{Proposition 4.3.6}]{GS}. Kummer theory gives the identification \(\operatorname{Br}(E)[7]=H^2(E,\mu_7)\) \cite[{Corollary 4.4.9}]{GS}. The Merkurjev--Suslin theorem \cite[{Theorem 8.6.5}]{GS} identifies \(K_2^M(L)/7\) with \(H^2(L,\mu_7^{\otimes 2})\) by cup products. Identify the \emph{first} tensor factor with \(\mathbb Z/7\) over \(L\) by sending \(\zeta\) to one. Thus for any \(\alpha\in\operatorname{Br}(F)[7]\) there is an expression
\[
\operatorname{res}_{L/F}\alpha=\sum_j \chi_j\smile(a_j)_L,
\qquad \chi_j\in H^1(L,\mathbb Z/7),\quad a_j\in F^\times. \tag{15}
\]
The identification using \(\zeta\) was made only over \(L\). The two coefficient modules in the cup products are restrictions of the constant module \(\mathbb Z/7\) and the natural module \(\mu_7\) over \(F\).

By restriction followed by corestriction and the projection formula \cite[{Proposition 4.2.10 and the end of \S{}4.2 with Proposition 3.4.10(3)}]{GS}, we obtain
\[
n\alpha=\sum_j (\operatorname{cor}_{L/F}\chi_j)\smile(a_j)_F. \tag{16}
\]
Indeed \((a_j)_L\) is the restriction of \((a_j)_F\) \cite[{Lemma 4.6.2}]{GS}. Each nonzero corestricted character defines a cyclic extension of degree seven by taking its kernel. Its cup product in (16) gives the corresponding cyclic class \cite[{Proposition 4.7.3 and Proposition 3.4.9, as applied in the proof of Proposition 4.7.1}]{GS}. This last identification uses the Kummer coboundary in the second slot and a character in the first, and requires no choice of a primitive root in \(F\). A zero corestricted character contributes the trivial class. Choose \(r\) with \(rn\equiv 1\bmod 7\). Multiplying (16) by \(r\) recovers \(\alpha\) and preserves the cyclic presentation of each nonzero term, since \(r[(\chi,a)]=[(\chi,a^r)]\). This proves Theorem A.
\end{proof}

The descent steps of \S{}\S{}2--4 apply to any cyclic sextic extension in characteristic different from two; the finite-field hypothesis on the constants enters solely in Lemma 5.1, at the passage from (12) to negation. In characteristic zero, for example with \(d=-7\) over \(\mathbb Q\), the matrices of \(T_s\) and the dilation have positive real determinant, whereas negation has negative determinant. Thus that passage does not give the corresponding characteristic-zero statement.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}